\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=6in,textheight=9.1in,centering]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Counterexample to the Halving-Line Conjecture for Straight-Line Crossing Minimizers},pdfauthor={Adam Henriksson},pdfsubject={Crossing minimizers and halving lines on thirty points},pdfkeywords={halving lines, rectilinear crossing number, discrete geometry}}
\newtheorem{theorem}{Theorem}
\newcommand{\coordinaterows}{%
$1$ & $590$ & $1274$ & $387681678$ & $837215129$ \\
$2$ & $651$ & $1222$ & $213895655$ & $1342564097$ \\
$3$ & $671$ & $1247$ & $232278465$ & $1230963233$ \\
$4$ & $706$ & $1225$ & $1094903336$ & $631016955$ \\
$5$ & $771$ & $1243$ & $214881513$ & $1338032129$ \\
$6$ & $974$ & $1232$ & $240326393$ & $1304067595$ \\
$7$ & $1391$ & $1234$ & $-15537544$ & $1676694082$ \\
$8$ & $720$ & $1230$ & $-19554696$ & $1682589705$ \\
$9$ & $1474$ & $1234$ & $496210384$ & $522885660$ \\
$10$ & $1190$ & $1236$ & $172740348$ & $459232569$ \\
$11$ & $613$ & $1173$ & $-38071127$ & $77897739$ \\
$12$ & $622$ & $1268$ & $-18949230$ & $1681705401$ \\
$13$ & $590$ & $1281$ & $-590294206$ & $-1067751738$ \\
$14$ & $585$ & $1329$ & $-864759151$ & $-1403870280$ \\
$15$ & $540$ & $1388$ & $-949235394$ & $-1511858095$ \\
$16$ & $504$ & $1467$ & $-1755191872$ & $-2921440780$ \\
$17$ & $465$ & $1536$ & $-3893924657$ & $-6569011013$ \\
$18$ & $580$ & $1334$ & $-5170244677$ & $-8760686337$ \\
$19$ & $454$ & $1556$ & $-3089903111$ & $-5188304876$ \\
$20$ & $473$ & $1521$ & $659905413$ & $762534361$ \\
$21$ & $667$ & $1250$ & $745702343$ & $568109804$ \\
$22$ & $599$ & $1218$ & $789281519$ & $595554016$ \\
$23$ & $607$ & $1168$ & $-16218297$ & $1677726344$ \\
$24$ & $544$ & $1102$ & $1080589436$ & $671297299$ \\
$25$ & $442$ & $852$ & $1035716110$ & $657501849$ \\
$26$ & $149$ & $295$ & $1221940360$ & $645761755$ \\
$27$ & $31$ & $60$ & $9639406828$ & $1615628784$ \\
$28$ & $532$ & $1067$ & $1248429450$ & $648794106$ \\
$29$ & $0$ & $0$ & $1222027907$ & $645751937$ \\
$30$ & $74$ & $143$ & $466111004$ & $975266951$ \\
}

\title[Halving lines and crossing minimizers]{A counterexample to the halving-line conjecture\\for straight-line crossing minimizers}
\author{Adam Henriksson}
\date{10 November 2026; revised 12 November 2026}
\subjclass[2020]{52C30, 05C62}
\keywords{Halving lines, rectilinear crossing number, computer-assisted proof}
\begin{document}
\begin{abstract}
\normalsize
We give a computer-assisted proof that no set of 30 points in general position simultaneously minimizes rectilinear crossings and maximizes halving lines. Every crossing minimizer has exactly 69 halving lines, as follows from the results of Cetina et al. We provide integer coordinates for a set with 70 halving lines and verify its counts by exact arithmetic. This improves the published lower bound for $H_{30}$ from 69 to 70; the known upper bound is 72. The accompanying Lean formalization proves the result, including the crossing lower bound of $9\,726$.
\end{abstract}
\maketitle
\markboth{HALVING LINES AND CROSSING MINIMIZERS}{HALVING LINES AND CROSSING MINIMIZERS}

\section{Introduction}
Let $S$ be a set of $n$ points in the plane in general position, meaning that no three points lie on a line. Join every pair of points by a straight segment. We write $c(S)$ for the number of unordered pairs of segments whose interiors intersect. A \emph{halving line} passes through two points of $S$ and divides the remaining points as evenly as possible between its two open sides. For $n=30$, each side contains 14 points. Write $h(S)$ for the number of halving lines, $c_n$ for the minimum of $c(S)$, and $H_n$ for the maximum of $h(S)$ over all sets of size $n$ in general position.

Aichholzer, Garc\'ia, Orden and Ramos~\cite[Section~4]{aichholzer} posed the problem of proving that sets minimizing crossings maximize halving lines. Rodrigo et al.~\cite[Conjecture~1]{rodrigo} state the conjecture explicitly for every crossing minimizer. We disprove it for $n=30$. In fact, no set of 30 points attains both optima.

There had already been evidence against the conjecture. Rodrigo and L\'opez~\cite{rodrigo2018} constructed a set of 32 points with 74 halving lines and obtained a conditional consequence for the crossing minimum. Rodrigo et al.~\cite{rodrigo} later improved several bounds for odd numbers of points and described them as further evidence, without a refutation. The more recent constructions of Rodrigo, Lantar\'on and L\'opez~\cite{rodrigo2026} improve bounds for other values of $n$.

For 30 points, the table of \'{A}brego et al.~\cite[Table~2]{abrego2012} gives the bounds $69\le H_{30}\le72$; see also Bereg and Haghpanah~\cite{bereg}. Our set $Q$ raises the lower bound to 70. The crossing minimum $c_{30}=9\,726$ was proved by Cetina et al.~\cite[Theorem~2]{cetina}; the matching construction is due to Aichholzer's Rectilinear Crossing Number project~\cite{rcn}. We use a set $P$ attaining this bound, with coordinates taken from Chappell's archived record~\cite{chappell}.

\section{The result and its proof}
\begin{theorem}\label{thm:main}
Every crossing-minimal set of 30 points in general position has exactly 69 halving lines. There is a set of 30 points in general position with 70 halving lines. Consequently, no set of 30 points in general position simultaneously minimizes rectilinear crossings and maximizes halving lines. Moreover,
\[
70\le H_{30}\le72.
\]
\end{theorem}

\begin{proof}
We first verify the two sets $P$ and $Q$ listed in Appendix~\ref{app:coordinates}. For three points $a,b,c$, let
\[
D(a,b,c)=(b_x-a_x)(c_y-a_y)-(b_y-a_y)(c_x-a_x).
\]
The sign of $D(a,b,c)$ records the side of the directed line $ab$ on which $c$ lies. All triples in each set have nonzero determinant, so both sets are in general position. A line through $a,b$ is a halving line exactly when the other 28 points give 14 positive and 14 negative signs. Two segments cross in their interiors exactly when the endpoints of each lie on opposite sides of the line through the other. We test the three pairings of every four-point subset. Exact integer arithmetic gives
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Set & $c(S)$ & $h(S)$\\
\midrule
$P$ & $9\,726$ & $69$\\
$Q$ & $9\,865$ & $70$\\
\bottomrule
\end{tabular}
\end{center}
Thus $Q$ proves $H_{30}\ge70$. Since $c_{30}=9\,726$ by Cetina et al.~\cite{cetina}, $P$ is a crossing minimizer.

We now show that every minimizer has the same halving-line count. This follows from the bounds used in Sections~4--5 of~\cite{cetina}; we give the calculation. For a 30-point set $S$, let $e_k$ count the pairs of points whose line has exactly $k$ of the remaining points on its smaller side, and put $E_k=\sum_{j=0}^k e_j$. In particular, $h(S)=e_{14}$ and
\begin{equation}\label{eq:partition}
h(S)=435-E_{13}.
\end{equation}
The crossing identity of Lov\'asz et al.~\cite{lovasz} and \'{A}brego and Fern\'andez-Merchant~\cite{abrego2005} gives
\begin{equation}\label{eq:crossing}
c(S)=\sum_{k=0}^{13}(27-2k)E_k-3\,045.
\end{equation}
The bound of Aichholzer et al.~\cite{aichholzer} gives, for $0\le k\le12$,
\begin{equation}\label{eq:low}
E_k\ge L_k:=3\binom{k+2}{2}+3\binom{k-8}{2},
\end{equation}
where the second binomial coefficient is zero when $k<10$. These lower bounds satisfy
\[
L_{12}=291,\qquad \sum_{k=0}^{12}(27-2k)L_k=12\,405.
\]
Also, \'{A}brego et al.~\cite{abrego2008,abrego2012} proved that $e_{14}\le e_{13}$. Equivalently,
\begin{equation}\label{eq:middle}
E_{13}\ge435-\left\lfloor\frac{435-E_{12}}{2}\right\rfloor.
\end{equation}
This already implies $h(S)\le72$, since $E_{12}\ge291$.

To see why a crossing minimizer attains every bound in~\eqref{eq:low}, write $\delta_k=E_k-L_k\ge0$ for $0\le k\le12$. Equations~\eqref{eq:crossing} and~\eqref{eq:middle} imply
\begin{equation}\label{eq:excess}
c(S)\ge9\,723+\sum_{k=0}^{12}(27-2k)\delta_k
                    +\left\lceil\frac{\delta_{12}}{2}\right\rceil.
\end{equation}
If some $\delta_k>0$ with $k\le11$, its coefficient is at least 5, so $c(S)\ge9\,728$. If $\delta_{12}>0$, the last two terms contribute at least $3+1$, so $c(S)\ge9\,727$. A minimizer has $c(S)=9\,726$, hence all the $\delta_k$ vanish. Therefore
\[
c(S)=9\,360+E_{13},\qquad h(S)=435-E_{13},
\]
and so
\begin{equation}\label{eq:sum}
c(S)+h(S)=9\,795.
\end{equation}
It follows that every minimizer has $h(S)=9\,795-9\,726=69$. Since $Q$ has 70 halving lines, no crossing minimizer maximizes halving lines.
\end{proof}

\section{Computations and formal proof}
The \href{https://zenodo.org/records/24151619/files/halving_lines_package_v2.zip?download=1}{companion package} contains the coordinates, two exact-arithmetic checking programs, and the paper's source. The \href{https://zenodo.org/records/24151619/files/halving_lines_lean_v2.zip?download=1}{Lean project} is available separately on Zenodo. The Python program enumerates the triples and segment intersections used above. An independent C++ program obtains the crossing counts from the numbers of points on either side of each line. Both programs check general position and count the halving lines.

The formalization uses Lean~4~\cite{lean} and Mathlib~\cite{mathlib}. It proves the statements of Theorem~\ref{thm:main} over real planar configurations, including the lower bound $c(S)\ge9\,726$ and the exact counts for $P$ and $Q$. The final part of the crossing lower-bound proof differs from the argument in~\cite{cetina}: it reduces the remaining cases to four finite state calculations. Lean checks the certificates for these calculations and the argument connecting them to the geometric configurations. The lower bound is therefore proved within the formalization rather than assumed from the cited paper.

The formal statements, including the result for every minimizer, are collected in \texttt{HalvingLinesMain.lean}. The original declaration \texttt{halving\_line\_counterexample} remains available. The file \texttt{instructions.txt} in the Lean archive explains how to replay the proof and compare it with this paper. The file \texttt{VERIFY.md} in the companion package describes the numerical checks.

\appendix
\Needspace{0.8\textheight}
\section{Integer coordinates}\label{app:coordinates}
Row $i$ gives $p_i\in P$ and $q_i\in Q$. The coordinates of $P$ are copied from the pinned record in~\cite{chappell}. Aichholzer's earlier construction supplied the crossing upper bound $9\,726$~\cite{rcn,cetina}. The same ordered coordinate lists are provided as \texttt{P.tsv} and \texttt{Q.tsv} in the supplementary material.
\begin{center}
\small
\setlength{\tabcolsep}{10pt}
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{@{}rrrrr@{}}
\toprule
& \multicolumn{2}{c}{$P$} & \multicolumn{2}{c}{$Q$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$i$ & $x$ & $y$ & $x$ & $y$\\
\midrule
\coordinaterows
\bottomrule
\end{tabular}
\end{center}

\medskip
\noindent\textbf{Use of AI tools.} The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from \mbox{GPT-6.1 Sol} and \mbox{GPT-6 Astra}. The author is responsible for the content.

\Needspace{0.94\textheight}

\end{document}